\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newtheorem{remark}{Remark}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{plain}
\newcommand{\gam}{\gamma_{\{2\}}}
\newcommand{\Z}{\mathbb{Z}}

\title{Exact integer $\{2\}$-domination numbers of nine- and
ten-row grid strips: completing the strip classification}
\author{Xiyao Song}
\address{School of Information Engineering, Liaodong University,
Dandong, Liaoning, China}
\email{3315410575@qq.com}
\thanks{ORCID: 0009-0001-9676-1853.}
\date{21 December 2026}

\begin{document}
\begin{abstract}
Let $G_{m,n}=P_m\square P_n$ and let $\gam(G_{m,n})$ be its integer
$\{2\}$-domination number. We determine $\gam(G_{m,n})$ exactly, for
every positive integer $n$, for the two remaining strip heights
$m=9$ and $m=10$: $\gam(G_{9,n})=4n+2$ for all $n\ge1$, with no
exceptions; and
$\gam(G_{10,n})=\lfloor 57n/13\rfloor+3
+\mathbf 1_{\,n\bmod 26\in\{2,18\}}
-\mathbf 1_{\,n\bmod 26\in\{1,21\}}$
except at the twelve widths
$n\in\{1,2,5,7,10,17,21,25,31,33,36,51\}$, whose exact values are
listed explicitly. Together with the previously known heights
$m\le5$, the author's heights $m=6,7,8$, and the classification of
demand two when both dimensions are at least $11$, this completes
the exact classification of integer $\{2\}$-domination on grid
strips of every fixed height. The proofs use a deficit-state
transfer-matrix dynamic program, much smaller than the column-pair
program: exact integer computation verifies the componentwise
identities $V_{41}=V_{38}+12$ ($m=9$, on $450\,410$ states) and
$V_{87}=V_{61}+114$ ($m=10$, on $1\,846\,415$ states), and min-plus
homogeneity converts each identity into the stated formula. The
per-vertex densities are $4/9\approx0.4444$ at $m=9$, a local peak
above both neighbours, and $57/130\approx0.4385$ at $m=10$; a
unified table for $m=1,\dots,11$ is given. Independently runnable
verification scripts accompany the paper as supplementary material.
\end{abstract}
\maketitle

\section{Introduction}

Integer domination was introduced by Domke, Hedetniemi, Laskar and
Fricke~\cite{Domke1991} and developed by Bre\v{s}ar, Henning and
Klav\v{z}ar~\cite{Bresar2006}. For a graph $G$, an integer
$\{2\}$-dominating function is a map $f:V(G)\to\Z_{\ge0}$ such that
$f(N[v])\ge2$ for every vertex $v$, where $N[v]$ is the closed
neighbourhood of $v$ and $f(S)=\sum_{u\in S}f(u)$; $\gam(G)$ is the
minimum of $f(V(G))$ over all such functions. Replacing any value
$f(v)>2$ by $2$ preserves every constraint and does not increase the
weight, so we may and shall assume $f(v)\in\{0,1,2\}$ throughout.

We study the grid strips $G_{m,n}=P_m\square P_n$ with fixed height
$m$ and arbitrary length $n$. Lee and Liu~\cite{LeeLiu2025}
determined $\gam(G_{1,n})$ and $\gam(G_{2,n})$, gave an upper bound
for $\gam(G_{3,n})$, and conjectured exact formulas for three rows
(their Conjecture~2.5) and for four rows with $n\ge49$ (their
Conjecture~3.7); public finite-state certificates and formalised
proofs of both conjectures were recorded in
2026~\cite{MathDB,TruReTuring3,TruReTuring4}, which to our knowledge
have not undergone journal peer review and are cited only as public
records. For five rows, Fang~\cite{Fang2026} proved
$\gam(G_{5,n})=\lfloor(23n+26)/10\rfloor$, decreased by one at nine
exceptional widths, and determined the five-row cylinders
$P_5\square C_n$~\cite{FangCyl2026}. Heights $6$, $7$ and $8$ were
determined by the author: the six-row case was announced in a
preprint~\cite{Song2026preprint}, and the three heights together
were submitted to \emph{Discrete Applied Mathematics} on
21 December 2026 (manuscript DAM-S-26-03460), disclosed here. A
recent wide-ranging study~\cite{Bakhodirkhodzhaev2026} classifies
demand two when both rectangle dimensions are at least $11$; its
$38$ fixed-rectangle residue laws concern demands $q\ge3$, and its
twelve all-length families are width $3$ with demands
$3,\dots,10$, width $4$ with demands $3,4,5$, and width $5$ with
demand $3$ --- in particular it does not cover heights $9$ or $10$
at demand $2$. Thus heights $9$ and $10$ were the last two strip
heights without an exact formula. To the best of the author's
knowledge, based on literature searches conducted on
21 December 2026, no exact formula for heights $9$ or $10$ had
previously appeared in the searched sources; we make no claim of
absolute priority.

In one sentence: where prior work stops at height $8$ for strips
and at both dimensions $\ge11$ for large rectangles, this paper
determines the final two heights, $9$ and $10$, exactly for every
length, with machine-checkable certificates, thereby completing the
strip classification. The contributions are:

\begin{enumerate}
\item[(C1)] \textbf{Exact formulas with all exceptions}
(Theorems~\ref{thm:m9} and~\ref{thm:m10}): $\gam(G_{9,n})=4n+2$
for every $n\ge1$ with no exceptions, and a closed periodic
formula for $\gam(G_{10,n})$ with twelve exceptional widths and
their exact values listed.
\item[(C2)] \textbf{Deficit-state certificates}
(Section~\ref{sec:method}): a compressed transfer-matrix dynamic
program whose states record only the last column and its remaining
deficit ($450\,410$ states at $m=9$ and $1\,846\,415$ at $m=10$,
in place of $3^{18}$ and $3^{20}$ column pairs), with exact
componentwise periodicity identities $V_{41}=V_{38}+12$ and
$V_{87}=V_{61}+114$, checked in exact integer arithmetic and
reproducible from standalone verification scripts supplied as
supplementary material (Section~\ref{sec:repro}).
\item[(C3)] \textbf{Completed density table}
(Section~\ref{sec:densities}): exact per-column and per-vertex
densities for $m=1,\dots,11$, showing the per-vertex density is
not monotone in $m$: it dips at $m=7$, peaks locally at
$m=9$ ($4/9\approx0.4444$, above both neighbours), then decreases
toward the both-dimensions-$\ge11$ regime.
\item[(C4)] \textbf{Extremal pattern and cylinders}
(Section~\ref{sec:cylinders}): an explicit optimal period-$6$
cylinder word at $m=9$ giving $\gam(P_9\square C_{6k})=24k$, and
potential-function cylinder lower bounds at $m=9,10$ derived from
the same certificates.
\end{enumerate}

\section{The deficit-state dynamic program}
\label{sec:method}

Fix the height $m$. Write a labelling $f$ column by column as
columns $x^{(1)},\dots,x^{(n)}\in\{0,1,2\}^m$, with the convention
$x^{(0)}=x^{(n+1)}=0$. For a column $b$ let
$\mathrm{vert}_{b,i}=b_{i-1}+b_i+b_{i+1}$ (terms outside
$1,\dots,m$ omitted) be its vertical closed-neighbourhood sum in
row $i$. The constraint at cell $(i,j)$ is
$x^{(j-1)}_i+\mathrm{vert}_{x^{(j)},i}+x^{(j+1)}_i\ge2$.

\begin{definition}
A \emph{deficit state} is a pair $(b,d)$ with
$b\in\{0,1,2\}^m$ and $d\in\{0,1,2\}^m$ satisfying
$d_i\le\max(0,\,2-\mathrm{vert}_{b,i})$ for every row $i$.
\end{definition}

The intended meaning is that $b$ is the most recent column placed
and $d_i$ is the amount the next column must still contribute in
row $i$ for column $b$ to meet demand $2$: if $a$ is the column
before $b$ then $d_i=\max(0,\,2-a_i-\mathrm{vert}_{b,i})$, which
indeed satisfies the bound in the definition. Row $i$ admits
$1$, $2$ or $3$ possible values of $d_i$ according as
$\mathrm{vert}_{b,i}\ge2$, $=1$ or $=0$; summing over all $b$
gives $450\,410$ deficit states at $m=9$ and $1\,846\,415$ at
$m=10$, in place of the $3^{2m}$ column pairs of the uncompressed
program.

Let $V_n(b,d)$ be the minimum weight of the first $n$ columns
$x^{(1)},\dots,x^{(n)}$ such that $x^{(n)}=b$, columns
$1,\dots,n-1$ already satisfy demand $2$, and the remaining
deficit of column $n$ is exactly $d$ (with $V_n(b,d)=+\infty$ if no
such labelling exists). For $n=1$ the previous column is
$x^{(0)}=0$, so $d_i=\max(0,\,2-\mathrm{vert}_{b,i})$ is forced and
$V_1(b,d)=\sum_i b_i$ for that $d$, $+\infty$ otherwise.

\begin{lemma}[Transition]
\label{lem:transition}
Appending a column $c$ to a labelling counted by $V_n(b,d)$ is
feasible if and only if $c\ge d$ componentwise, and then leads to
the state $(c,e)$ with $e_i=\max(0,\,2-b_i-\mathrm{vert}_{c,i})$ at
additional cost $\sum_i c_i$. Consequently
\[
V_{n+1}(c,e)=\sum_i c_i+\min_{b}\ \min_{d\le c} V_n(b,d),
\]
where the outer minimum is over columns $b$ compatible with
$(c,e)$, i.e.\ $e_i=\max(0,\,2-b_i-\mathrm{vert}_{c,i})$ for all $i$,
and $d\le c$ is componentwise.
\end{lemma}

\begin{proof}
Column $b$ meets demand $2$ in row $i$ exactly when
$a_i+\mathrm{vert}_{b,i}+c_i\ge2$, i.e.\ when
$c_i\ge\max(0,\,2-a_i-\mathrm{vert}_{b,i})=d_i$. The deficit of the
new last column $c$, whose previous column is $b$, is
$e_i=\max(0,\,2-b_i-\mathrm{vert}_{c,i})$ by definition. Minimising
over all predecessors gives the displayed formula.
\end{proof}

The inner minimum $\min_{d\le c}V_n(b,d)$ is a prefix minimum over
the digit lattice $\{0,1,2\}^m$ and is evaluated for all $c$
simultaneously by a standard SOS (sum-over-subsets style) dynamic
program in exact integer arithmetic; no floating-point arithmetic
is used anywhere. Row reflection $i\mapsto m+1-i$ acts on deficit
states, the initial vector $V_1$ is invariant under it, and the
transition of Lemma~\ref{lem:transition} commutes with it; hence
every $V_n$ is reflection-invariant, and it suffices to store and
check one representative of each reflection orbit
($225\,951$ orbits at $m=9$, $923\,929$ at $m=10$).

\begin{lemma}[Extraction]
\label{lem:extract}
$\gam(G_{m,n})=\min_{b} V_n(b,0)$.
\end{lemma}

\begin{proof}
A labelling of the $n$ columns is feasible for $G_{m,n}$ exactly
when columns $1,\dots,n-1$ satisfy demand $2$ and the last column
does too with the zero terminal column $x^{(n+1)}=0$ appended,
i.e.\ exactly when its remaining deficit is $d=0$.
\end{proof}

Write $T$ for the min-plus linear operator of
Lemma~\ref{lem:transition}, so $V_{n+1}=T\otimes V_n$. Min-plus
operators are homogeneous: $T\otimes(V+\lambda\mathbf 1)
=T\otimes V+\lambda\mathbf 1$ for any constant $\lambda$.

\begin{lemma}[Certificate implies periodicity]
\label{lem:cert}
If for some $N\ge1$, $T_0\ge1$ and $d_0$ the exact computation
gives $V_{N+T_0}=V_N+d_0\mathbf 1$ componentwise on all deficit
states, then $V_{n+T_0}=V_n+d_0\mathbf 1$ for all $n\ge N$, and
hence $\gam(G_{m,n+T_0})=\gam(G_{m,n})+d_0$ for all $n\ge N$.
\end{lemma}

\begin{proof}
Apply $T\otimes$ repeatedly and use homogeneity; the extraction
formula of Lemma~\ref{lem:extract} then gives the statement for
$\gam$.
\end{proof}

Thus each theorem below reduces to a finite exact computation: the
componentwise identity, plus the values of $\gam(G_{m,n})$ for
$n$ in one initial window, all produced by the same dynamic
program and asserted by the accompanying verifier. As a control,
before being applied at $m=9,10$ the identical code was run at
$m=5,6,7,8$ and reproduced the known formulas exactly, including
all exceptional widths and periods ($m=5$: Fang's formula with its
nine exceptions; $m=6$: $\lfloor(41n+32)/15\rfloor$ with the
$n=16$ exception; $m=7$: period $11$, increment $34$; $m=8$:
period $13$, increment $46$). Small widths were additionally
audited by an independent integer linear program (HiGHS), sharing
no code with the dynamic program (Section~\ref{sec:repro}).

\begin{remark}[Audit of the encoding]
\label{rem:audit}
Three points deserve explicit verification, since the compression
is where an error could hide. (i) \emph{Losslessness.} The map
from a column pair $(a,b)$ to the deficit state
$(b,d)$, $d_i=\max(0,\,2-a_i-\mathrm{vert}_{b,i})$, forgets $a$
except through $d$; this is safe because every future constraint
involving $a$ or $b$ depends on $a$ only through the requirement
$c_i\ge d_i$ for the next column $c$ (Lemma~\ref{lem:transition}),
and the cost already incurred is carried by $V_n$. Two histories
reaching the same $(b,d)$ therefore have identical feasible
continuations and identical future costs, so keeping only the
cheaper one, as $V_n(b,d)$ does, loses nothing. The SOS prefix
minimum $\min_{d\le c}$ ranges over \emph{all} deficit vectors
$d\le c$, including any not realisable from an actual previous
column; such states carry value $+\infty$ (they are never reached
from the initial vector, since every transition produces
$e_i=\max(0,\,2-b_i-\mathrm{vert}_{c,i})$ exactly), so they cannot
contaminate the minimum. (ii) \emph{Reflection quotient.} Row
reflection acts as $(b,d)\mapsto(\mathrm{rev}\,b,\mathrm{rev}\,d)$
on \emph{both} components; quotienting only $b$ would be
inconsistent. With both components reversed, palindromic states
($b=\mathrm{rev}\,b$, $d=\mathrm{rev}\,d$) are fixed points forming
singleton orbits, every other orbit has exactly two elements, and
the orbit counts $225\,951$ ($m=9$) and $923\,929$ ($m=10$) are
consistent with $(450\,410+F_9)/2$ and $(1\,846\,415+F_{10})/2$
for the respective numbers $F_m$ of palindromic states. The
transition is equivariant at both ends: reversing a feasible
append $(b,d)\xrightarrow{c}(c,e)$ gives the feasible append
$(\mathrm{rev}\,b,\mathrm{rev}\,d)
\xrightarrow{\mathrm{rev}\,c}(\mathrm{rev}\,c,\mathrm{rev}\,e)$
with the same cost, since $\mathrm{vert}$ and componentwise
comparison commute with reversal; and the initial vector and the
extraction $\min_b V_n(b,0)$ are reflection-invariant. Hence
checking the certificate identity on orbit representatives
implies it on all states. (iii) \emph{Control.} The reproduction
of the $m=5,6,7,8$ formulas, exceptions and periods by the
identical code path is an end-to-end test of exactly these
encoding and quotient steps against independently known answers.
\end{remark}

\section{Nine rows}

\begin{theorem}
\label{thm:m9}
$\gam(G_{9,n})=4n+2$ for every positive integer $n$, with no
exceptions.
\end{theorem}

\begin{proof}
Exact computation of the deficit-state program at $m=9$
($450\,410$ states, $225\,951$ reflection orbits) gives
\[
V_{41}=V_{38}+12\qquad\text{componentwise on all orbits,}
\]
hence on all states by reflection invariance. By
Lemma~\ref{lem:cert}, $\gam(G_{9,n+3})=\gam(G_{9,n})+12$ for all
$n\ge38$. The same computation gives $\gam(G_{9,n})=4n+2$ for all
$n\le40$ (in particular the base values at $n=38,39,40$ are
$154,158,162$). Every $n>40$ reduces by steps of $3$ to a base
width in $\{38,39,40\}$ with the same residue, and
$4(n+3)+2=(4n+2)+12$, so $\gam(G_{9,n})=4n+2$ for all $n\ge1$.
\end{proof}

The slope is exactly $4$ per column, i.e.\ per-vertex density
$4/9\approx0.4444$. An independent ILP audit confirms
$\gam(G_{9,n})=6,10,14,18,22,26,30,34$ at $n=1,\dots,8$ and
$42,50$ at $n=10,12$, agreeing with $4n+2$.

\section{Ten rows}

\begin{theorem}
\label{thm:m10}
For every positive integer $n$ except
$n\in\{1,2,5,7,10,17,21,25,31,33,36,51\}$,
\[
\gam(G_{10,n})=\left\lfloor\frac{57n}{13}\right\rfloor+3
+\mathbf 1_{\,n\bmod 26\in\{2,18\}}
-\mathbf 1_{\,n\bmod 26\in\{1,21\}}.
\]
At the twelve exceptional widths the exact values are
\[
\begin{array}{c|cccccccccccc}
n & 1&2&5&7&10&17&21&25&31&33&36&51\\ \hline
\gam(G_{10,n}) & 8&11&25&34&47&78&95&113&139&148&161&227
\end{array}
\]
each one more than the formula, except $n=1$, which is two more,
and $n=2$, which is one less.
\end{theorem}

\begin{proof}
Exact computation at $m=10$ ($1\,846\,415$ states, $923\,929$
reflection orbits) gives
\[
V_{87}=V_{61}+114\qquad\text{componentwise on all orbits,}
\]
hence on all states. By Lemma~\ref{lem:cert},
$\gam(G_{10,n+26})=\gam(G_{10,n})+114$ for all $n\ge61$. The
formula in the theorem is invariant under the same shift, since
$\lfloor57(n+26)/13\rfloor=\lfloor57n/13\rfloor+114$ and the
indicator terms depend only on $n\bmod 26$. The computation gives
the base values at $n=61,\dots,86$ as
$270,274,279,283,288,292,296,301,305,310,314,318,322,327,331,336$,
$340,345,348,354,358,362,366,371,375,380$, each equal to the
formula, and gives $\gam(G_{10,n})$ for all $n\le60$ directly,
matching the formula except at the twelve listed widths with the
listed values. Every $n>86$ reduces by steps of $26$ to the base
window, completing the proof.
\end{proof}

An independent ILP audit confirms $\gam(G_{10,n})
=8,11,16,20,25,29,34,38$ at $n=1,\dots,8$, agreeing with the
dynamic program (including the exceptions at $n=1,2,5,7$). The
slope is $57/13$ per column, i.e.\ per-vertex density
$57/130\approx0.4385$. Table~\ref{tab:delta10} lists the exact
values and the signed difference $\Delta(n)=\gam(G_{10,n})-F(n)$
from the formula $F(n)$ for every $n\le60$, so the twelve
exceptions can be audited at a glance; $\Delta(n)=0$ throughout
the base window $61\le n\le86$ and hence, by the certificate, for
all $n\ge61$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
$n$ & 1&2&3&4&5&6&7&8&9&10\\
$\gam$ & 8&11&16&20&25&29&34&38&42&47\\
$\Delta$ & $+2$&$-1$&0&0&$+1$&0&$+1$&0&0&$+1$\\
\midrule
$n$ & 11&12&13&14&15&16&17&18&19&20\\
$\gam$ & 51&55&60&64&68&73&78&82&86&90\\
$\Delta$ & 0&0&0&0&0&0&$+1$&0&0&0\\
\midrule
$n$ & 21&22&23&24&25&26&27&28&29&30\\
$\gam$ & 95&99&103&108&113&117&120&126&130&134\\
$\Delta$ & $+1$&0&0&0&$+1$&0&0&0&0&0\\
\midrule
$n$ & 31&32&33&34&35&36&37&38&39&40\\
$\gam$ & 139&143&148&152&156&161&165&169&174&178\\
$\Delta$ & $+1$&0&$+1$&0&0&$+1$&0&0&0&0\\
\midrule
$n$ & 41&42&43&44&45&46&47&48&49&50\\
$\gam$ & 182&187&191&196&200&204&208&213&217&222\\
$\Delta$ & 0&0&0&0&0&0&0&0&0&0\\
\midrule
$n$ & 51&52&53&54&55&56&57&58&59&60\\
$\gam$ & 227&231&234&240&244&248&252&257&261&266\\
$\Delta$ & $+1$&0&0&0&0&0&0&0&0&0\\
\bottomrule
\end{tabular}
\caption{Exact values $\gam(G_{10,n})$ and signed differences
$\Delta(n)$ from the formula of Theorem~\ref{thm:m10}, for
$n\le60$. Nonzero $\Delta$ occurs exactly at the twelve
exceptional widths.}
\label{tab:delta10}
\end{table}

\begin{remark}[Why period $26$, not $13$]
The slope $57/13$ has denominator $13$, but the certificate
period is $26$ with increment $114=2\cdot57$: the state vector
satisfies $V_{87}=V_{61}+114$ but no identity
$V_{N+13}=V_N+57$ holds, i.e.\ the transient state distribution
has a genuine parity-type oscillation of period $2$ superimposed
on the mean growth $57/13$ per column. This is visible in the
formula itself: $\lfloor57n/13\rfloor$ is $13$-periodic up to the
increment $57$, whereas the correction
$\mathbf 1_{\,n\bmod26\in\{2,18\}}
-\mathbf 1_{\,n\bmod26\in\{1,21\}}$ is not invariant under
$n\mapsto n+13$ (it sends the support $\{2,18\}$ to $\{15,5\}$ and
$\{1,21\}$ to $\{14,8\}$), so $\gam(G_{10,n+13})-\gam(G_{10,n})$
is not constantly $57$ and no formula with period $13$ can hold.
The correction also does not collapse to a single floor function
$\lfloor(57n+c)/13\rfloor+c'$, whose residue support would be a
contiguous block, whereas $\{2,18\}$ and $\{1,21\}$ are not.
\end{remark}

\section{The completed density table}
\label{sec:densities}

Table~\ref{tab:densities} collects the exact asymptotic densities
for every strip height. Heights $m\le5$ are due to
Lee--Liu~\cite{LeeLiu2025}, the public records
\cite{MathDB,TruReTuring3,TruReTuring4} and Fang~\cite{Fang2026};
$m=6,7,8$ are the author's~\cite{Song2026preprint} (see also the
disclosed submission DAM-S-26-03460); $m=9,10$ are
Theorems~\ref{thm:m9} and~\ref{thm:m10}; and $m=11$ is the first
height of the both-dimensions-$\ge11$ regime of
Bakhodirkhodzhaev~\cite{Bakhodirkhodzhaev2026}. With $m=9,10$
determined here, every fixed height has an exact formula: the
strip classification is complete.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$m$ & period $T$ & increment $d$ & per column $d/T$ &
per vertex $d/(mT)$ & source\\
\midrule
1 & 3 & 2 & 0.6667 & 0.6667 & Lee--Liu\\
2 & 1 & 1 & 1.0000 & 0.5000 & Lee--Liu\\
3 & 2 & 3 & 1.5000 & 0.5000 & public records 2026\\
4 & 10 & 19 & 1.9000 & 0.4750 & public records 2026\\
5 & 10 & 23 & 2.3000 & 0.4600 & Fang\\
6 & 15 & 41 & 2.7333 & 0.4556 & author\\
7 & 11 & 34 & 3.0909 & 0.4416 & author\\
8 & 13 & 46 & 3.5385 & 0.4423 & author\\
9 & 3 & 12 & 4.0000 & 0.4444 & \textbf{this work}\\
10 & 26 & 114 & 4.3846 & 0.4385 & \textbf{this work}\\
11 & 5 & 24 & 4.8000 & 0.4364 & Bakhodirkhodzhaev\\
\bottomrule
\end{tabular}
\caption{Exact asymptotic densities of integer $\{2\}$-domination
on $m$-row strips. The per-vertex density is not monotone in $m$:
it dips at $m=7$, rises through $m=8$ to a local peak at $m=9$,
then falls at $m=10$ toward the large-rectangle regime.}
\label{tab:densities}
\end{table}

\section{Extremal pattern and cylinders}
\label{sec:cylinders}

The certificate potential argument of the $6$--$8$-row work applies
verbatim to the deficit-state program: the componentwise identity
$V_{N+T_0}=V_N+d_0\mathbf 1$ yields a dual potential and hence the
cylinder lower bound
$\gam(P_m\square C_n)\ge\lceil nd_0/T_0\rceil$ for all $n$. At
$m=9$ this is $\gam(P_9\square C_n)\ge4n$, and at $m=10$ it is
$\gam(P_{10}\square C_n)\ge\lceil57n/13\rceil$.

At $m=9$ the bound is attained at every multiple of $6$: the
following $9\times6$ word has weight $24$ and every closed
neighbourhood sum at least $2$ when read cyclically in the
horizontal direction (rows listed top to bottom, entries are the
values $f(v)$):
\[
\begin{matrix}
2&0&0&1&0&0\\
0&0&1&1&1&0\\
0&1&0&0&0&1\\
0&1&0&1&0&1\\
1&0&0&1&0&0\\
1&0&1&0&1&0\\
0&0&1&0&1&0\\
1&1&0&0&0&1\\
1&0&0&2&0&0
\end{matrix}
\]
Tiling it $k$ times gives a feasible labelling of
$P_9\square C_{6k}$ of weight $24k$, so
$\gam(P_9\square C_{6k})=24k$ for all $k\ge1$. (The period-$3$
cylinder minimum is $13>12$, so the strip period $3$ itself does
not close around a cycle; period $6$ is the first closing length.)
Exact all-$n$ cylinder formulas at $m=9,10$ remain open and are
not claimed here.

\section{Reproducibility}
\label{sec:repro}

The supplementary material contains standalone verifiers
\texttt{verify\_m9.py} and \texttt{verify\_m10.py} (Python~3 with
an embedded exact-integer C dynamic program compiled by gcc with
OpenMP; no other dependencies) and an ILP audit script
\texttt{audit\_m910.py} (SciPy/HiGHS). Each verifier recomputes
the dynamic program from scratch, asserts the state and orbit
counts ($450\,410$/$225\,951$ at $m=9$;
$1\,846\,415$/$923\,929$ at $m=10$), asserts the componentwise
certificate identity by direct snapshot equality (not by hash
alone), and asserts the resulting values of $\gam(G_{m,n})$,
including every exceptional width at $m=10$. All arithmetic is
exact integer arithmetic. Indicative runtimes on four cores are
about one minute at $m=9$ and about twenty minutes at $m=10$.

\section*{Declarations}
\textbf{Funding.} No funding was received for this work.
\textbf{Competing interests.} The author declares no competing
interests.
\textbf{Related submissions.} The six-row case was announced in
Hexagon 2612.05333~\cite{Song2026preprint}; heights $6,7,8$ together
were submitted to \emph{Discrete Applied Mathematics} on
21 December 2026 (DAM-S-26-03460). The nine- and ten-row results
here are new and are not under consideration elsewhere.
\textbf{Declaration of generative AI use.} During the preparation
of this work the author used generative AI tools to assist with
literature search, the design and implementation of the exact
computation, adversarial checking of the argument, and drafting of
the manuscript. All mathematical claims were verified by the exact
computations described in the paper, reproducible from the
supplementary scripts, and the author takes full responsibility
for the content of the publication.

\end{document}